\documentclass[12pt,reqno]{amsart}
\usepackage{amsmath, amsfonts, amssymb, amsthm, hyperref,mathtools}
\usepackage{bm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[expansion=false]{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\allowdisplaybreaks[4]
\def\l{\left}
\def\r{\right}

\def\t{\text}
\def\f{\frac}

\def\eq{\equiv}

\def\Z{\mathbb Z}

\def\N{\mathbb N}
\def\Q{\mathbb Q}

\def\1{{\bf 1}}

\def\jacob #1#2{\genfrac{(}{)}{}{}{#1}{#2}}
\def\pmod #1{\ ({\rm{mod}}\ #1)}

\def\<{\langle}
\def\>{\rangle}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}[section]

\newtheorem{proposition}{Proposition}[section]

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]
\numberwithin{equation}{section}
\makeatletter
\@namedef{subjclassname@2020}{%
  \textup{2020} Mathematics Subject Classification}
\makeatother

\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\eps}{\varepsilon}

\hypersetup{pdftitle={On some supercongruences involving binomial coefficients},
pdfauthor={Bo Jiang and Zhi-Wei Sun}}
\begin{document}
\hbox{Preprint}
\medskip

\title[On some supercongruences involving binomial coefficients]
{On some supercongruences \\ involving binomial coefficients}
\author{Bo Jiang}
\address {(Bo Jiang) School of Mathematics, Nanjing
University, Nanjing 210093, People's Republic of China}
\email{bjiang@smail.nju.edu.cn}

\author{Zhi-Wei Sun}
\address {(Zhi-Wei Sun, corresponding author) School of Mathematics, Nanjing
University, Nanjing 210093, People's Republic of China}
\email{zwsun@nju.edu.cn}

\keywords{Binomial coefficients, supercongruences,  truncated hypergeometric series.
\newline \indent 2020 {\it Mathematics Subject Classification}. Primary 11B65; Secondary 05A10, 11A07, 33C20.
\newline \indent Supported by the National Natural Science Foundation of China (grant no. 11971222).}
\begin{abstract}

We establish supercongruences for weighted convolutions of powers of generalized binomial coefficients, including several conjectures of Z.-W. Sun. Our proofs use finite-field polynomial sums, telescoping identities, harmonic congruences, and classical hypergeometric summations. One of our results states that
for every odd prime $p$ we have
\[
\sum_{k=0}^{p-1}(-1)^k(2k+1)^3
\sum_{j=0}^k\binom{-\frac12}{j}^3\binom{-\frac12}{k-j}^3
\equiv-\frac35p^2\pmod {p^5}.
\]
\end{abstract}
\maketitle

\section{Introduction}
For $n\in\N=\{0,1,2,\ldots\}$ the truncated hypergeometric series ${}_{r+1}F_r$ are defined by
\[
{}_{r+1}F_r\bigg[\begin{matrix}\alpha_0&\alpha_1&\cdots&\alpha_r\\ &\beta_1&\cdots&\beta_r\end{matrix}\bigg|\ z\bigg]_n:=\sum_{k=0}^{n}\f{(\alpha_0)_k\cdots(\alpha_r)_k}{(\beta_1)_k\cdots(\beta_r)_k}\cdot\f{z^k}{k!},
\]
where the parameters and $z$ are complex numbers, the denominators in the indicated finite sum are nonzero, and
\[
(\alpha)_k:=
\begin{cases}
	\displaystyle \prod_{j=0}^{k-1}(\alpha+j),\quad&\t{if $k\geq1$},\vspace{1mm}\\
	\displaystyle 1,\quad&\t{if $k=0$},
\end{cases}
\]
is the rising factorial (Pochhammer symbol). 

Let $p$ be an odd prime. Write $\Zp$ for the ring of $p$-adic integers and $\Fp$ for the field with $p$ elements. Congruences modulo a power of $p$ are interpreted in $\Zp$. For $x\in\Zp$ and an integer $n\ge0$, set
\[
\binom{x}{0}=1,\qquad
\binom{x}{n}=\frac{x(x-1)\cdots(x-n+1)}{n!}\quad(n\ge1).
\]
The Bernoulli numbers $B_m$ are defined by
$z/(e^z-1)=\sum_{m\ge0}B_mz^m/m!$. For $0\le m\le p-2$,
the recursion $B_0=1$ and
$\sum_{i=0}^m\binom{m+1}{i}B_i=0$ for $m\ge1$
shows by induction that $B_m\in\Zp$. The notation
$\jacob{a}{p}$ stands for the Legendre symbol. We use
$q_p(2)=(2^{p-1}-1)/p$ for the Fermat quotient.
We also write
\[
H_0=H_0^{(m)}=0,\qquad H_n=\sum_{r=1}^n\frac1r,\qquad
H_n^{(m)}=\sum_{r=1}^n\frac1{r^m}\quad(m\ge1).
\]
The elementary identity
\begin{equation}
	H_{p-1-u}\equiv H_u\pmod p\qquad(0\le u\le p-1)               \label{p-1-u}
\end{equation}
will be used repeatedly. It follows from $H_{p-1}\equiv0\pmod p$ and
$(p-r)^{-1}\equiv-r^{-1}\pmod p$.

Wang and Sun \cite[Theorem 5.1]{SunZW1} established four of the
congruences in \cite[Conjecture 36(i)--(ii)]{ZWSO}. These are not
among the results asserted below. We address further congruences from
\cite[Conjectures 35--36]{ZWSO}, as well as the alternating form of the
last congruence in Conjecture 36(i).

\begin{theorem}\label{thm:p5-fourth-cubic}
	Let $p>11$ be prime. If $p\equiv\pm1\pmod5$, then
	\[
	\sum_{k=0}^{p-1}(2k+1)^3\sum_{j=0}^k
	\binom{-\frac15}{j}^4\binom{-\frac45}{k-j}^4\equiv0\pmod {p^2}.
	\]
	If $p\equiv\pm2\pmod5$, then
	\[
	\sum_{k=0}^{p-1}(2k+1)^3\sum_{j=0}^k
	\binom{-\frac25}{j}^4\binom{-\frac35}{k-j}^4\equiv0\pmod {p^2}.
	\]
\end{theorem}

\begin{theorem}\label{thm:p5-fifth-linear}
	Let $p$ be an odd prime. If $p\equiv4\pmod5$, then
	\[
	\sum_{k=0}^{p-1}(-1)^k(2k+1)\sum_{j=0}^k
	\binom{-\frac15}{j}^5\binom{-\frac45}{k-j}^5\equiv0\pmod {p^2}.
	\]
	If $p\equiv3\pmod5$, then
	\[
	\sum_{k=0}^{p-1}(-1)^k(2k+1)\sum_{j=0}^k
	\binom{-\frac25}{j}^5\binom{-\frac35}{k-j}^5\equiv0\pmod {p^2}.
	\]
\end{theorem}

\begin{theorem}\label{thm:p6-fifth-linear}
	For any prime $p>7$, we have
	\[
	\sum_{k=0}^{p-1}(-1)^k(2k+1)\sum_{j=0}^k
	\binom{-\frac16}{j}^5\binom{-\frac56}{k-j}^5\equiv0\pmod {p^2}.
	\]
\end{theorem}

\begin{theorem}\label{thm:p6-fourth-cubic}
	For any prime $p>7$, we have
	\[
	\sum_{k=0}^{p-1}(2k+1)^3\sum_{j=0}^k
	\binom{-\frac16}{j}^4\binom{-\frac56}{k-j}^4\equiv0\pmod {p^2}.
	\]
\end{theorem}

\begin{theorem}\label{thm:p6-fifth-cubic}
	For any prime $p>20$, we have
	\[
	\sum_{k=0}^{p-1}(-1)^k(2k+1)^3\sum_{j=0}^k
	\binom{-\frac16}{j}^5\binom{-\frac56}{k-j}^5\equiv0\pmod {p^2}.
	\]
\end{theorem}

\begin{theorem}\label{thm:half-cubic}
	For every odd prime $p$, we have
	\[
	\sum_{k=0}^{p-1}(-1)^k(2k+1)^3
	\sum_{j=0}^k\binom{-\frac12}{j}^3\binom{-\frac12}{k-j}^3
	\equiv-\frac35p^2\pmod {p^5}.
	\]
\end{theorem}

\begin{theorem}\label{thm:half-linear}
	For every prime $p>3$,
	\[
	\sum_{k=0}^{p-1}(-1)^k(2k+1)
	\sum_{j=0}^k\binom{-\frac12}{j}^3\binom{-\frac12}{k-j}^3
	\equiv p^2+\frac72p^5B_{p-3}\pmod {p^6}.
	\]
\end{theorem}

\begin{theorem}\label{thm:third-linear}
	For every prime $p>3$,
	\[
	\sum_{k=0}^{p-1}(-1)^k(2k+1)
	\sum_{j=0}^k\binom{-\frac13}{j}^3\binom{-\frac23}{k-j}^3
	\equiv\frac p3\left(\jacob{p}{3}+2p\right)\pmod {p^4}.
	\]
\end{theorem}

\begin{theorem}\label{thm:variable}
	Let $p$ be an odd prime and $x\in\Z_p$.
	\begin{enumerate}
		\item If $3x\not\equiv\pm1,2,4\pmod p$, then
		\[
		\sum_{k=0}^{p-1}(-1)^k(2k+1)^3\sum_{j=0}^k
		\binom{-x}{j}^3\binom{x-1}{k-j}^3\equiv0\pmod {p^2}.
		\]
		\item If $p>5$ and $x=\pm\{p-\jacob{p}{3}\}/3$, then the same congruence holds.
	\end{enumerate}
\end{theorem}

\begin{remark}
Theorems \ref{thm:p5-fourth-cubic} and \ref{thm:p5-fifth-linear}
are from \cite[Conjecture 36(iii)]{ZWSO}, while
Theorems \ref{thm:p6-fifth-linear} and \ref{thm:p6-fourth-cubic}
are from Conjecture 36(i). In the last display of Conjecture 36(i),
the inner summation and the alternating factor appear to have been
omitted. Theorem \ref{thm:p6-fifth-cubic} treats the alternating
convolution. Restoring the inner summation alone, without the factor
$(-1)^k$, does not give a valid congruence: for $p=23$ the resulting
sum is $161\pmod{529}$.
Theorems \ref{thm:half-cubic} and \ref{thm:variable} are from
\cite[Conjecture 35(iv)]{ZWSO}, and Theorems \ref{thm:half-linear}
and \ref{thm:third-linear} are from Conjecture 35(iii).
\end{remark}

\section{Proofs of Theorems \ref{thm:p5-fourth-cubic}--\ref{thm:p6-fifth-cubic}}

\begin{lemma}[Expansion near an integral residue]\label{lem:binom-expansion}
	Let $0\le n\le p-1$ be an integer, let $a=n+sp$ with $s\in\Zp$, and let $r\ge2$ be an integer. Then, for $0\le i\le n$,
	\[
	\binom{a}{i}^r\equiv
	\binom{n}{i}^r\left(1+rsp(H_n-H_{n-i})\right)\pmod {p^2}.
	\]
	If $n<i\le p-1$, then $\binom{a}{i}^r\equiv0\pmod {p^2}$.
\end{lemma}

\begin{proof}
	For $0\le i\le n$, we have
	\[
	\binom{n+sp}{i}
	=\binom ni\prod_{u=0}^{i-1}\left(1+\frac{sp}{n-u}\right)
	\equiv \binom ni\left(1+sp(H_n-H_{n-i})\right)\pmod {p^2}.
	\]
	Raising to the $r$-th power gives the first assertion. If $i>n$, the numerator of $\binom{a}{i}$ contains the factor $a-n=sp$ and $i!$ is a $p$-adic unit; hence $\binom{a}{i}^r$ is divisible by $p^r$, in particular by $p^2$.
\end{proof}

\begin{lemma}\label{lem:vanishing}
	Let $0\le q\le p-1$ be an integer, put $N=p-1-q$, and let $r\ge2$ and $d\ge0$ be integers with
	\begin{equation}	rq+d<p-1.                                                     \label{rq+d}
	\end{equation}
	
	Let $\eps\in\{0,1\}$ satisfy $\eps\equiv r\pmod2$. Then for every polynomial $R(X)\in\Zp[X]$ with $\deg R\le d$,
	\begin{equation}
	\sum_{\ell=0}^N (-1)^{\eps\ell}R(\ell)\binom N\ell^r\equiv0\pmod p,        \label{R0}
    \end{equation}
	and
	\begin{equation}
	\sum_{\ell=0}^N (-1)^{\eps\ell}R(\ell)\binom N\ell^r
	\bigl(H_\ell-H_{N-\ell}\bigr)\equiv0\pmod p.                  \label{RH0}
\end{equation}
\end{lemma}

\begin{proof}
	For $0\le\ell\le N$,
	\[
	\binom N\ell=\binom{p-1-q}{\ell}
	\equiv (-1)^\ell\binom{q+\ell}{q}\pmod p.
	\]
	Since $\eps\equiv r\pmod2$,
	\begin{equation}
	(-1)^{\eps\ell}\binom N\ell^r
	\equiv \frac1{(q!)^r}\prod_{a=1}^q(\ell+a)^r\pmod p.           \label{l+a}
    \end{equation}
	For $N<\ell\le p-1$, the product $\prod_{a=1}^q(\ell+a)$ contains the factor $p$, so the right-hand side of \eqref{l+a} is $0\pmod p$. Hence the sum in \eqref{R0} can be extended to a complete residue system modulo $p$:
	\[
	\sum_{\ell=0}^N (-1)^{\eps\ell}R(\ell)\binom N\ell^r
	\equiv \frac1{(q!)^r}\sum_{\ell=0}^{p-1}R(\ell)\prod_{a=1}^q(\ell+a)^r\pmod p.
	\]
	The summand is a polynomial in $\ell$ of degree at most $rq+d<p-1$. The sum over $\Fp$ of every polynomial of degree $<p-1$ is $0$, proving \eqref{R0}.
	
	For \eqref{RH0}, the case $q=0$ follows from \eqref{p-1-u}. For $q>0$, by \eqref{p-1-u}, we have
	\[
	H_{N-\ell}=H_{p-1-(q+\ell)}\equiv H_{q+\ell}\pmod p,
	\]
	so
	\begin{equation}
		H_\ell-H_{N-\ell}\equiv -\sum_{a=1}^q\frac1{\ell+a}\pmod p.               \label{Hl-H(N-l)}
	\end{equation}
	
	Combining \eqref{l+a} and \eqref{Hl-H(N-l)}, the summand in \eqref{RH0} is congruent to the value at $\ell$ of the polynomial
	\[
	-\frac{R(X)}{(q!)^r}\sum_{a=1}^q (X+a)^{r-1}
	\prod_{\substack{1\le b\le q\\ b\ne a}}(X+b)^r.
	\]
	This polynomial has degree at most $d+rq-1<p-1$, and it vanishes at all $\ell=N+1,\ldots,p-1$. Extending again to $\ell=0,\ldots,p-1$ gives a complete sum of a polynomial of degree $<p-1$, hence $0\pmod p$.
\end{proof}

\begin{proposition}[Complementary-parameter vanishing]\label{prop:master}
	Let $r\ge2$ be an integer, let $d$ be a positive odd integer, let $\eps\in\{0,1\}$ satisfy $\eps\equiv r\pmod2$, and let $0\le q\le p-1$ be an integer, and put $N=p-1-q$. Suppose
	
	\[rq+d<p-1.\]                                       
	Let $a,b\in\Zp$ be of the form
	\begin{equation}
		a=q+sp,
		\qquad
		b=N+tp,
		\qquad
		s+t=-1.                                                       \label{aqbNst}
	\end{equation}
	
	Then
	\begin{equation}\label{2k+1,d,a,b}
	\sum_{k=0}^{p-1}(-1)^{\eps k}(2k+1)^d
	\sum_{j=0}^k \binom aj^r\binom b{k-j}^r\equiv0\pmod {p^2}.
	\end{equation}
\end{proposition}

\begin{proof}
	Writing $k=i+\ell$, the left side of \eqref{2k+1,d,a,b} is
	\[
	S=\sum_{\substack{i,\ell\ge0\\ i+\ell\le p-1}}
	(-1)^{\eps(i+\ell)}X^d\binom ai^r\binom b\ell^r\ \ \t{with}\ \ 
	X=2i+2\ell+1.
	\]
	By Lemma \ref{lem:binom-expansion}, all terms with $i>q$ or $\ell>N$ are $0\pmod {p^2}$. Since $q+N=p-1$, the remaining rectangle lies inside the triangle. Hence
	\begin{equation}
		S\equiv \sum_{i=0}^q\sum_{\ell=0}^N
		(-1)^{\eps(i+\ell)}X^d\binom ai^r\binom b\ell^r\pmod {p^2}.       \label{S,d,a,b}
	\end{equation}

	Put $A_i=\binom qi^r$ and $B_\ell=\binom N\ell^r$. Lemma \ref{lem:binom-expansion} gives
	\[
	\binom ai^r\equiv A_i\{1+rsp(H_q-H_{q-i})\}\pmod {p^2},
	\]
	\[
	\binom b\ell^r\equiv B_\ell\{1+rtp(H_N-H_{N-\ell})\}\pmod {p^2}.
	\]
	Thus
	\begin{equation}
	S\equiv T_0+rp(sT_1+tT_2)\pmod {p^2},                         \label{ST012}
    \end{equation}
	where
	\[
	T_0=\sum_{i=0}^q\sum_{\ell=0}^N(-1)^{\eps(i+\ell)}X^dA_iB_\ell,
	\]
	\[
	T_1=\sum_{i=0}^q\sum_{\ell=0}^N(-1)^{\eps(i+\ell)}X^dA_iB_\ell(H_q-H_{q-i}),
	\]
	\[
	T_2=\sum_{i=0}^q\sum_{\ell=0}^N(-1)^{\eps(i+\ell)}X^dA_iB_\ell(H_N-H_{N-\ell}).
	\]
	
	For fixed $i$, $X^d$ is a polynomial in $\ell$ of degree $d$. Lemma \ref{lem:vanishing} gives the inner $\ell$-sum in $T_1$ as $0\pmod p$, and therefore
	\begin{equation}
		T_1\equiv0\pmod p.  \label{T1,0}
	\end{equation}

	For $T_0$, use the involution $(i,\ell)\mapsto(q-i,N-\ell)$. Since $q+N=p-1$, the sign is preserved and $X$ is replaced by $2p-X$. Also $A_{q-i}=A_i$ and $B_{N-\ell}=B_\ell$. Hence
	\[
	2T_0=\sum_{i,\ell}(-1)^{\eps(i+\ell)}A_iB_\ell\{X^d+(2p-X)^d\}.
	\]
	Because $d$ is odd,
	\[
	X^d+(2p-X)^d\equiv 2dpX^{d-1}\pmod {p^2}.
	\]
	By Lemma \ref{lem:vanishing}, now with a polynomial in $\ell$ of degree $d-1$, the resulting double sum is $0\pmod p$. Thus
	\begin{equation}
	T_0\equiv0\pmod{p^2}.                          \label{T0,0}
	\end{equation}

	For $T_2$, the same involution gives, modulo $p$,
	\[
	T_2\equiv -\sum_{i=0}^q\sum_{\ell=0}^N
	(-1)^{\eps(i+\ell)}X^dA_iB_\ell(H_N-H_\ell)\pmod p.
	\]
	Adding this congruence to the original expression for $T_2$ gives
	\[
	2T_2\equiv\sum_{i=0}^q\sum_{\ell=0}^N
	(-1)^{\eps(i+\ell)}X^dA_iB_\ell(H_\ell-H_{N-\ell})\pmod p.
	\]
	For fixed $i$, Lemma \ref{lem:vanishing}, in its harmonic form \eqref{RH0}, applies with $R(\ell)=X^d$. Therefore $T_2\equiv0\pmod p$. Together with \eqref{ST012}, \eqref{T1,0}, and \eqref{T0,0}, this proves \eqref{2k+1,d,a,b}.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:p5-fourth-cubic}]

Write $p=5q+c$, $c\in\{1,2,3,4\}$, and $N=p-1-q$. The convolution is symmetric in the two parameters, so we may relabel them as $a,b$ with
\[
a\equiv q\pmod p,
\qquad b\equiv N\pmod p,
\qquad a+b=-1.
\]
We have
\[
\begin{array}{c|c|c}
	\toprule
	p\bmod5& \text{pair in the statement} & a\equiv q\pmod p\\
	\midrule
	1& -1/5,-4/5& -1/5\\
	4& -1/5,-4/5& -4/5\\
	2& -2/5,-3/5& -2/5\\
	3& -2/5,-3/5& -3/5\\
	\bottomrule
\end{array}
\]
Then $a=q+sp$, $b=N+tp$, $s+t=-1$. We apply Proposition \ref{prop:master} with $r=4$, $d=3$, and $\eps=0$. The degree condition is $4q+3<p-1$, which is exactly $q+c>4$ and holds for every prime $p>11$ in the four residue classes. This proves the theorem.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:p5-fifth-linear}]

If $p=5q+4$, use the pair $a=-4/5$, $b=-1/5$; if $p=5q+3$, use $a=-3/5$, $b=-2/5$. In either case $a=q-p/5$, $b=N-4p/5$, where $N=p-1-q$, and the original convolution is unchanged by swapping the two parameters. Apply Proposition \ref{prop:master} with $r=5$, $d=1$, and $\eps=1$. The degree condition $5q+1<p-1$ is equivalent to $p-c+1<p-1$, i.e. $c>2$, and this holds for $c=3,4$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:p6-fifth-linear}]

Let $q=\lfloor p/6\rfloor$ and $N=p-1-q$. Since $p>7$, either $p=6q+1$ or $p=6q+5$. By symmetry of the convolution, we may write the two parameters as
\[
a=q-\frac p6,
\qquad b=N-\frac{5p}{6}.
\]
Apply Proposition \ref{prop:master} with $r=5$, $d=1$, and $\eps=1$. The condition $5q+1<p-1$ is immediate when $p=6q+5$, and when $p=6q+1$ it is $q>1$, which follows from $p>7$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:p6-fourth-cubic}]

Use the same $q,N,a,b$ as in Theorem \ref{thm:p6-fifth-linear}, but apply Proposition \ref{prop:master} with $r=4$, $d=3$, and $\eps=0$. The degree condition is $4q+3<p-1$, which is clear for $p=6q+5$ and, for $p=6q+1$, is $q>1$. Since $p>7$, it holds.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:p6-fifth-cubic}]

Again use $q=\lfloor p/6\rfloor$, $N=p-1-q$, and after a possible interchange of the two parameters take
\[
a=q-\frac p6\ \ \t{and}\ \ 
b=N-\frac{5p}{6}.
\]
Apply Proposition \ref{prop:master} with $r=5$, $d=3$, and $\eps=1$. The condition $5q+3<p-1$ is automatic for $p=6q+5$, while for $p=6q+1$ it becomes $q>2$. Since $p>20$, this holds in both residue classes.
\end{proof}

\section{Proof of Theorem \ref{thm:half-cubic}}

This section proves the congruence
\begin{equation}
	\sum_{k=0}^{p-1}(-1)^k(2k+1)^3
	\sum_{j=0}^k\binom{-\frac12}{j}^3\binom{-\frac12}{k-j}^3
	\equiv-\frac35p^2\pmod {p^5}.  \label{2k+1,3,-1/2}
\end{equation}

Put
\[
e_m=\frac{(1/2)_m}{m!}=\frac{\binom{2m}{m}}{4^m},
\qquad u_m=e_m^3.
\]
Since $\binom{-1/2}{m}=(-1)^m e_m$, the signs cancel and the left side of \eqref{2k+1,3,-1/2} equals
\begin{equation}
	S_p=\sum_{\substack{i,j\ge0\\i+j\le p-1}}(2i+2j+1)^3u_iu_j.     \label{Sp,uij}
\end{equation}

\begin{lemma}[A telescoping identity]\label{lem:half-cubic-telescope}
	Let $F(i,j)=u_iu_j$. Define
	\[
	R(i,j)=\frac{4i^3(4i^2+24ij+4i+20j^2+4j-3)}{5(i+j)},
	\]
	\[
	T(i,j)=\frac{4j^3(20i^2+24ij+4i+4j^2+4j-3)}{5(i+j)},
	\]
	with $R(0,0)=T(0,0)=0$. Then
	\begin{equation}
		\begin{aligned}
			(2i+2j+1)^3F(i,j)
			&=R(i+1,j)F(i+1,j)-R(i,j)F(i,j)\\
			&\quad+T(i,j+1)F(i,j+1)-T(i,j)F(i,j).
		\end{aligned}                              \label{FRTij}
	\end{equation}

	Consequently,
	\begin{equation}
	S_p=\frac8{5p}\sum_{j=0}^{p-1}(p-j)^3(16jp+4p^2+4p-3)u_ju_{p-j}. \label{Sp,j,p-j}
	\end{equation}
\end{lemma}

\begin{proof}
	The ratio $u_{m+1}/u_m=(2m+1)^3/(8(m+1)^3)$ reduces \eqref{FRTij}, after division by $F(i,j)$, to the following identity (where $k=i+j>0$):
\[
\begin{aligned}
&(2i+1)^3\bigl(4(k+1)^2+4(k+1)-3+16j(k+1)\bigr)k\\
&\quad+(2j+1)^3\bigl(4(k+1)^2+4(k+1)-3+16i(k+1)\bigr)k\\
&\quad-8(k+1)\bigl\{i^3(4k^2+4k-3+16jk)
                    +j^3(4k^2+4k-3+16ik)\bigr\}\\
&\hspace{15mm}=10k(k+1)(2k+1)^3.
\end{aligned}
\]
This follows by expansion using $k=i+j$. At $(i,j)=(0,0)$ both
forward differences are $1/2$, so the identity also holds there. Summing \eqref{FRTij} over $i,j\ge0$, $i+j\le p-1$, all interior terms cancel; the lower boundary terms vanish because of the factors $i^3$ and $j^3$. Simplifying the remaining boundary $i+j=p$ gives \eqref{Sp,j,p-j}.
\end{proof}

\begin{lemma}
	Put 
	\begin{equation*}
		Y_n=\sum_{j=1}^n\frac{H_{j-1}}{j^2},\quad L_n=\sum_{j=1}^{n}\frac{3(H_{n-j}-H_{j-1})^2-H_{n-j}^{(2)}-H_{j-1}^{(2)}}{j}.
	\end{equation*}
	For each integer $n\ge1$, we have
	\begin{equation}
		\sum_{s=1}^{n}\frac{H_n^{(2)}-H_{n-s}^{(2)}}{s}=H_n^{(3)}-Y_n,\label{induction1}
	\end{equation}
	\begin{equation}
		\sum_{s=1}^{n}\frac{H_n-H_{n-s}}{s}=H_n^{(2)},\label{induction2}
	\end{equation}
	\begin{equation}
		L_n=H_n^3+H_nH_n^{(2)}-2H_n^{(3)}.\label{induction3}
	\end{equation}
\end{lemma}
\begin{proof}
	We prove this lemma by induction.
	For $n=1$, it is easy to check that \eqref{induction1}-\eqref{induction3} are correct.
	Suppose that the identities hold for $n=m-1$ with $m\ge2$.
	We have
	\begin{align*}
		&\sum_{s=1}^{m}\frac{H_m^{(2)}-H_{m-s}^{(2)}}{s}-\sum_{s=1}^{m-1}\frac{H_{m-1}^{(2)}-H_{m-1-s}^{(2)}}{s}
		\\=&\sum_{s=1}^{m-1}\frac{1/m^2-1/(m-s)^2}{s}+\frac{H_m^{(2)}}{m}=-\sum_{s=1}^{m-1}(\frac{1}{m^2(m-s)}+\frac{1}{m(m-s)^2})+\frac{H_m^{(2)}}{m}
		\\=&-\frac{H_{m-1}}{m^2}-\frac{H_{m-1}^{(2)}}{m}+\frac{H_m^{(2)}}{m}
		=\frac{1}{m^3}-\frac{H_{m-1}}{m^2}=H_m^{(3)}-Y_m-(H_{m-1}^{(3)}-Y_{m-1}).
	\end{align*}
	So we prove \eqref{induction1}
	
	We have
	\begin{align*}
		&\sum_{s=1}^{m}\frac{H_m-H_{m-s}}{s}-\sum_{s=1}^{m-1}\frac{H_{m-1}-H_{m-1-s}}{s}
		\\=&\sum_{s=1}^{m-1}\frac{1/m-1/(m-s)}{s}+\frac{H_m}{m}=-\sum_{s=1}^{m-1}\frac{1}{m(m-s)}+\frac{H_m}{m}
		\\=&-\frac{H_{m-1}}{m}+\frac{H_m}{m}=\frac{1}{m^2}=H_m^{(2)}-H_{m-1}^{(2)}.
	\end{align*}
	So we prove \eqref{induction2}.
	
	We have
	\begin{align*}
L_m-L_{m-1}
 &=6\sum_{j=1}^{m-1}\frac{H_{m-1-j}-H_{j-1}}{j(m-j)}
   +2\sum_{j=1}^{m-1}\frac1{j(m-j)^2}
   +\frac{3H_{m-1}^2-H_{m-1}^{(2)}}m.
\end{align*}
The first sum vanishes by the substitution $j\mapsto m-j$, and
\[
\sum_{j=1}^{m-1}\frac1{j(m-j)^2}
=\frac{2H_{m-1}}{m^2}+\frac{H_{m-1}^{(2)}}m.
\]
Consequently,
\begin{align*}
L_m-L_{m-1}
 &=\frac{3H_{m-1}^2+H_{m-1}^{(2)}}m+\frac{4H_{m-1}}{m^2}\\
 &=\bigl(H_m^3+H_mH_m^{(2)}-2H_m^{(3)}\bigr)\\
 &\quad-\bigl(H_{m-1}^3+H_{m-1}H_{m-1}^{(2)}-2H_{m-1}^{(3)}\bigr).
\end{align*}
	This proves the third identity and completes the induction.
\end{proof}

\begin{lemma}[Two half-harmonic sums]\label{lem:half-sums-basic}
	Let $p\ge7$, $n=(p-1)/2$, $q=q_p(2)=(2^{p-1}-1)/p$, and
	\[
	D_j=H_{2j-1}-H_{j-1}\qquad(1\le j\le n).
	\]
	Then
	\begin{equation}
		H_n\equiv-2q+pq^2\pmod {p^2},\qquad H_n^{(2)}\equiv0\pmod p,          \label{Hn,p2,Hn2,p}
	\end{equation}
	
	\begin{equation}
		\sum_{j=1}^n jD_j\equiv-\frac3{16}-\frac18q\pmod p,                  \label{jDj}
	\end{equation}
	
	\begin{equation}
	\sum_{j=1}^n\frac{D_j}{j}\equiv-q^2\pmod p.                          \label{Dj/j}
	\end{equation}
\end{lemma}

\begin{proof}
	The congruence for $H_n$ is Lehmer's congruence and $H_n^{(2)}\equiv0\pmod p$ follows by pairing $r$ with $p-r$ in $H_{p-1}^{(2)}$. The detailed proof of \eqref{Hn,p2,Hn2,p} can be seen in \cite[Theorem 5.2(c) and Corollary 5.2]{ZHSC}. For completeness, we give the reductions for \eqref{jDj} and \eqref{Dj/j}. Put
	\[
	O_j=\sum_{r=1}^j\frac1{2r-1};
	\qquad D_j=O_j-\frac12H_{j-1}.
	\]
	Since $O_n=H_{p-1}-\frac12H_n\equiv q\pmod p$ and
	\[
	\frac1{2r-1}\equiv-\frac1{2(n-r+1)}\pmod p,
	\]
	one obtains, after interchanging summations,
	\[
	\sum_{j=1}^n\frac{O_j}{j}
	=\sum_{r=1}^n\frac{H_n-H_{r-1}}{2r-1}
	\equiv-\sum_{s=1}^{n}\frac{H_n-H_{n-s}}{2s}\eq -\frac12H_n^{(2)}\equiv0\pmod p.
	\]
	Also
	\[
	\sum_{j=1}^n\frac{H_{j-1}}j=\frac12(H_n^2-H_n^{(2)})\equiv2q^2\pmod p,
	\]
	which gives \eqref{Dj/j}. Similarly,
	\[
	\sum_{j=1}^n jO_j
	=\sum_{r=1}^n\frac1{2r-1}\sum_{j=r}^n j.
	\]
	Using
	\[
	\sum_{j=r}^n j=\frac{n(n+1)}2-\frac{r(r-1)}2,
	\qquad
	\frac{r(r-1)}{2r-1}=\frac{2r-1}{4}-\frac1{4(2r-1)},
	\]
	we get $\sum_{j=1}^n jO_j\equiv-1/32\pmod p$. Finally,
	\[
	\sum_{j=1}^n jH_{j-1}
	=\frac{n(n+1)}2H_{n-1}-\frac{(n-1)(n+2)}4
	\equiv\frac5{16}+\frac14q\pmod p,
	\]
	and \eqref{jDj} follows.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:half-cubic}]

The cases $p=3,5$ are checked directly (in particular, $-3p^2/5$ is $5$-integral when $p=5$):
\[
S_3=\frac{5859}{256}\equiv-\frac35\cdot3^2\pmod {3^5}\ \ \t{and}\ \ 
S_5=\frac{89905735}{1048576}\equiv-\frac35\cdot5^2\pmod {5^5}.
\]
Assume $p\ge7$. Use the boundary formula \eqref{Sp,j,p-j}. The $j=0$ term is
\begin{equation}
	S_0=\frac85p^2(4p^2+4p-3)u_p.                                  \label{S0,up}
\end{equation}

By Wolstenholme's congruence $\binom{2p}{p}\equiv2\pmod {p^3}$ and
$4^p=4(1+pq)^2$, where $q=q_p(2)$,
\[
u_p=e_p^3\equiv\frac18(1-6pq+21p^2q^2)\pmod {p^3}.
\]
Thus
\begin{equation}
	S_0\equiv-\frac35p^2+\frac{4+18q}{5}p^3+\frac{4-24q-63q^2}{5}p^4
	\pmod {p^5}.                                                     \label{S0,p5}
\end{equation}

Pair the $j$-term and the $(p-j)$-term in \eqref{Sp,j,p-j} for $1\le j\le n=(p-1)/2$. A product expansion gives
\begin{equation}
	\frac1p\binom{2j}{j}\binom{2p-2j}{p-j}
	\equiv -\frac2j(1+2pD_j)\pmod {p^2}.                              \label{2j,j,p2}
\end{equation}

Indeed,
\begin{equation}\label{central-product}
\frac1p\binom{2j}{j}\binom{2p-2j}{p-j}
= -\frac1j\binom{2p}{p}
\prod_{r=1}^{j-1}\left(1-\frac pr\right)^2
\prod_{r=1}^{2j-1}\left(1-\frac{2p}{r}\right)^{-1}.
\end{equation}
This equality follows by cancelling factorials; expanding the products
and using Wolstenholme's congruence gives \eqref{2j,j,p2}. Since $4^p=4(1+pq)^2$,
\begin{equation}
	\left(\frac{e_je_{p-j}}p\right)^3
	\equiv -\frac1{8j^3}\{1+6p(D_j-q)\}\pmod {p^2}.                   \label{ejep-j,p2}
\end{equation}

The paired contribution is
\[
S_1=\frac{8p^3}{5}\sum_{j=1}^n Q_j\left(\frac{e_je_{p-j}}p\right)^3,
\]
where
\[
Q_j=\frac{(p-j)^3(16jp+4p^2+4p-3)+j^3(16(p-j)p+4p^2+4p-3)}p.
\]
Modulo $p^2$,
\begin{equation}
	Q_j\equiv -32j^4-9j^2+p(64j^3+12j^2+9j).                        \label{Qj}
\end{equation}

From \eqref{ejep-j,p2} and \eqref{Qj},
\begin{equation}
	S_1\equiv\frac{8p^3}{5}(A_0+pA_1)\pmod {p^5},                   \label{S1,p5,A0,A1}
\end{equation}
where
\[
A_0=\sum_{j=1}^n\left(4j+\frac9{8j}\right),
\]
\[
A_1=\sum_{j=1}^n\left[(6D_j-6q)\left(4j+\frac9{8j}\right)-8-\frac3{2j}-\frac9{8j^2}\right].
\]
By Lemma \ref{lem:half-sums-basic},
\begin{equation}
	A_0=2n(n+1)+\frac98H_n
	\equiv -\frac12-\frac94q+\frac98pq^2\pmod {p^2},                 \label{A0,p2}
\end{equation}
and
\begin{equation}
	A_1\equiv\frac{27}{4}q^2+3q-\frac12\pmod p.                     \label{A1,p2}
\end{equation}

Consequently
\begin{equation}
	S_1\equiv -\frac{4+18q}{5}p^3+\frac{63q^2+24q-4}{5}p^4\pmod {p^5}. \label{S1,p5}
\end{equation}

Adding \eqref{S0,p5} and \eqref{S1,p5} gives $S_p\equiv-3p^2/5\pmod {p^5}$.
\end{proof}

\section{Proof of Theorem \ref{thm:half-linear}}

We next prove
\begin{equation}
	\sum_{k=0}^{p-1}(-1)^k(2k+1)
	\sum_{j=0}^k\binom{-\frac12}{j}^3\binom{-\frac12}{k-j}^3
	\equiv p^2+\frac72p^5B_{p-3}\pmod {p^6}.                         \label{2k+1,-1/2,p6}
\end{equation}

Here $B_m$ is the $m$-th Bernoulli number.

\begin{lemma}
	Let $H_n(s,t)=\sum_{1\leq i<j\leq n}\frac{1}{i^sj^t}$. For any prime $p>3$, we have
	\begin{equation}
		H_{\frac{p-1}{2}}(1,2)\eq \frac{3}{2}B_{p-3}\pmod{p},\quad H_{\frac{p-1}{2}}(2,1)\eq \frac{1}{2}B_{p-3}\pmod{p}.
	\end{equation}
\end{lemma}
\begin{remark}
	These evaluations are the cases $(a,b)=(1,2),(2,1)$ of \cite[Lemma 1]{HPTNJacobi}; see also \cite[Section 3, (v)]{HPTN}.
\end{remark}

\begin{lemma}
	For any prime $p>3$ and $n=(p-1)/2$, we have
	\begin{equation}
		\sum_{1\leq i,j\leq n\atop i+j>n}\frac{1}{ij}= H_n^{(2)},\quad\sum_{1\leq i,j\leq n\atop i+j>n}\frac{1}{i^2j}\eq -\frac{7}{2}B_{p-3}\pmod{p}.
	\end{equation}
\end{lemma}

\begin{proof}
	Applying that $1/(ij)=(1/i+1/j)/(i+j)$, we have
	\begin{align*}
	\sum_{1\leq i,j\leq n\atop i+j>n}\frac{1}{ij}=&H_n^2-\sum_{1\leq i,j\leq n\atop i+j\leq n}\frac{1}{ij}=H_n^2-\sum_{k=2}^{n}\frac{1}{k}\sum_{i=1}^{k-1}(\frac{1}{i}+\frac{1}{k-i})
		\\=&H_n^2-2\sum_{k=2}^{n}\frac{H_{k-1}}{k}=H_n^2-(H_n^2-H_n^{(2)})=H_n^{(2)}.
	\end{align*}
	We have
	\begin{align*}
		&\sum_{1\leq i,j\leq n\atop i+j>n}\frac{1}{i^2j}
		\\=&H_nH_n^{(2)}-\sum_{1\leq i,j\leq n\atop i+j\leq n}\frac{1}{i^2j}\eq -\sum_{1\leq i<k\leq n}\frac{1}{i^2(k-i)}\eq -\sum_{1\leq i<k\leq n}(\frac{1}{i^2k}+\frac{1}{ik^2}+\frac{1}{(k-i)k^2})
		\\\eq&-\l(H_n(2,1)+2H_n(1,2)\r)\eq -\frac{7}{2}B_{p-3}\pmod{p}.
	\end{align*}
\end{proof}

\begin{lemma}[Higher half-harmonic evaluations]\label{lem:half-high}
	Let $p>3$, $n=(p-1)/2$, $q=q_p(2)$, and
	\[
	D_j=H_{2j-1}-H_{j-1},\qquad E_j=D_j-q.
	\]
	Set
	\[
	C_j=18E_j^2+6H_{2j-1}^{(2)}-3H_{j-1}^{(2)}+3q^2.
	\]
	Then
	\begin{equation}
		H_n\equiv-2q+pq^2-p^2\left(\frac23q^3+\frac7{12}B_{p-3}\right)\pmod {p^3}, \label{Hn,p3}
	\end{equation}
	
	\begin{equation}
		H_n^{(2)}\equiv\frac73pB_{p-3}\pmod {p^2},\qquad
		H_n^{(3)}\equiv-2B_{p-3}\pmod p,      \label{Hn2,p2,Hn3,p}
	\end{equation}
	
	\begin{equation}
		\sum_{j=1}^n\frac{E_j}{j}\equiv q^2+\frac7{24}pB_{p-3}\pmod {p^2}, \label{Ej/j,p2}
	\end{equation}
	
    \begin{equation}
	    \sum_{j=1}^n\frac{E_j}{j^2}\equiv B_{p-3}\pmod p,\qquad
	    \sum_{j=1}^n\frac{C_j}{j}\equiv-18q^3+6B_{p-3}\pmod p.            \label{Ej/j2,p,Cj/j,p}
	\end{equation}
\end{lemma}

\begin{proof}
	The first congruence is \cite[Theorem 5.2(c)]{ZHSC};
the next two follow from \cite[Corollary 5.2]{ZHSC} for $p>5$
and are checked directly for $p=5$ ($n=2$). Put
$O_j=\sum_{r=1}^j(2r-1)^{-1}$, so that
$D_j=O_j-H_{j-1}/2$. The remaining three are obtained from them by finite rearrangements; we spell out the reductions to show there is no hidden analytic input. 
	
	Applying that $1/(p-2i)\eq-1/(2i)-p/(4i^2)\pmod{p^2}$, we have
	\begin{align*}
		\sum_{j=1}^n\frac{E_j}{j}=&\sum_{1\leq i,j\leq n,i+j>n}\frac{1}{j(p-2i)}-\frac{1}{4}(H_n^2-H_n^{(2)})-qH_n
		\\\eq&-\sum_{1\leq i,j\leq n,i+j>n}\frac{1}{2ij}-\frac{p}{4}\sum_{1\leq i,j\leq n,i+j>n}\frac{1}{i^2j}-\frac{1}{4}(H_n^2-H_n^{(2)})-qH_n
		\\\eq& -\frac{1}{2}H_n^{(2)}-\frac{p}{4}(-\frac{7}{2}B_{p-3})-\frac{1}{4}(H_n^2-H_n^{(2)})-qH_n
		\\\eq&-\frac{1}{2}(\frac{7}{3}pB_{p-3})+\frac{7}{8}pB_{p-3}-\frac{1}{4}((-2q+pq^2)^2-\frac{7}{3}pB_{p-3})-q(-2q+pq^2)
		\\\eq&q^2+\frac{7}{24}pB_{p-3}\pmod{p^2}.
	\end{align*}
	
	We have
	\begin{align*}
		\sum_{j=1}^n\frac{E_j}{j^2}=&\sum_{j=1}^n\frac{O_j}{j^2}-\frac{1}{2}Y_n-qH_n^{(2)}
		\\=&\sum_{r=1}^n\frac{H_n^{(2)}-H_{r-1}^{(2)}}{2r-1}-\frac{1}{2}Y_n-qH_n^{(2)}
		\\\eq& -\sum_{s=1}^n\frac{H_n^{(2)}-H_{n-s}^{(2)}}{2s}-\frac{1}{2}Y_n-qH_n^{(2)}
		\\\eq&-\frac{1}{2}(H_n^{(3)}-Y_n)-\frac{1}{2}Y_n-qH_n^{(2)}
		\\\eq&B_{p-3}\pmod p.
	\end{align*}
	
	Since $O_j\equiv-(H_n-H_{n-j})/2$ and
$H_{2j-1}^{(2)}\equiv (H_n^{(2)}-H_{n-j}^{(2)}+H_{j-1}^{(2)})/4\pmod p$,
the definitions and $H_n\equiv-2q\pmod p$ give $C_j\eq \frac{3}{2}[3(H_{n-j}-H_{j-1})^2-H_{n-j}^{(2)}-H_{j-1}^{(2)}]+\frac{3}{4}H_n^2\pmod{p}$.
	
	We have
	\begin{align*}
		\sum_{j=1}^n\frac{C_j}{j}\eq&\frac{3}{2}L_n+\frac{3}{4}H_n^3
		\\\eq&\frac{3}{2}H_n^3+\frac{3}{2}H_nH_n^{(2)}-3H_n^{(3)}+\frac{3}{4}H_n^3
		\\\eq& \frac{9}{4}(-2q)^3-3(-2B_{p-3})\eq-18q^3+6B_{p-3}\pmod{p}.
	\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:half-linear}]

As before the sum is
\[
S_p=\sum_{\substack{i,j\ge0\\i+j\le p-1}}(2i+2j+1)u_iu_j.
\]
The elementary telescoping identity
\begin{equation}
	\begin{aligned}
		(2i+2j+1)u_iu_j
		&=\left(\frac{4(i+1)^3}{i+j+1}u_{i+1}u_j-\frac{4i^3}{i+j}u_iu_j\right)+\left(\frac{4(j+1)^3}{i+j+1}u_iu_{j+1}-\frac{4j^3}{i+j}u_iu_j\right)
	\end{aligned}                                       \label{2i+2j+1,uiuj}
\end{equation}

is understood with the two backward fractions equal to zero at $(i,j)=(0,0)$. It follows from $u_{m+1}/u_m=(2m+1)^3/(8(m+1)^3)$. Summing over the triangle gives
\begin{equation}
	S_p=\frac8p\sum_{j=0}^{p-1}(p-j)^3u_ju_{p-j}.       \label{Sp,uj,up-j}
\end{equation}

The $j=0$ term is $S_0=8p^2u_p$. Glaisher's refinement
\[
\binom{2p}{p}\equiv2\left(1-\frac23p^3B_{p-3}\right)\pmod {p^4}
\]
follows directly here: pairing $i$ and $p-i$ in the full harmonic sums
and using \eqref{Hn2,p2,Hn3,p} gives
$H_{p-1}\equiv-p^2B_{p-3}/3\pmod{p^3}$ and
$H_{p-1}^{(2)}\equiv2pB_{p-3}/3\pmod{p^2}$.
Also $H_{p-1}^{(3)}\equiv0\pmod p$. Expansion of
$\binom{2p}{p}/2=\prod_{i=1}^{p-1}(1+p/i)$ through degree three in $p$
now gives the displayed refinement. This, combined with $4^p=4(1+pq)^2$ gives
\[
u_p\equiv\frac18\left(1-6pq+21p^2q^2-p^3(56q^3+2B_{p-3})\right)\pmod {p^4}.
\]
Hence
\begin{equation}
	S_0\equiv p^2-6p^3q+21p^4q^2-p^5(56q^3+2B_{p-3})\pmod {p^6}.    \label{S0,p6}
\end{equation}

For $1\le j\le n$, expand the exact product \eqref{central-product}
through degree two in $p$ and divide by $4^p=4(1+pq)^2$. Using
$\binom{2p}{p}\equiv2\pmod{p^3}$, we get
\[
\frac{e_je_{p-j}}p
\equiv -\frac1{2j}\left(1+2pE_j+p^2\{2H_{2j-1}^{(2)}-H_{j-1}^{(2)}+2E_j^2+q^2\}\right)\pmod {p^3}.
\]
Thus
\begin{equation}
	\left(\frac{e_je_{p-j}}p\right)^3
	\equiv -\frac1{8j^3}\left(1+6pE_j+p^2C_j\right)\pmod {p^3}.       \label{ejep-j,p3}
\end{equation}

Pairing $j$ and $p-j$ in \eqref{Sp,uj,up-j}, using $(p-j)^3+j^3=p(p^2-3pj+3j^2)$ and $u_ju_{p-j}=p^3(e_je_{p-j}/p)^3$, yields
\begin{equation}
	\begin{aligned}
		S_1&\equiv -3p^3H_n
		+p^4\left(3H_n^{(2)}-18\sum_{j=1}^n\frac{E_j}{j}\right)+p^5\left(-H_n^{(3)}+18\sum_{j=1}^n\frac{E_j}{j^2}-3\sum_{j=1}^n\frac{C_j}{j}\right)
		\pmod {p^6}.
	\end{aligned}                                                     \label{S1,p6,1}
\end{equation}

Substituting Lemma \ref{lem:half-high} into \eqref{S1,p6,1} gives
\begin{equation}
	S_1\equiv6p^3q-21p^4q^2+p^5\left(56q^3+\frac{11}{2}B_{p-3}\right)\pmod {p^6}. \label{S1,p6,2}
\end{equation}

Adding \eqref{S0,p6} and \eqref{S1,p6,2} gives \eqref{2k+1,-1/2,p6}.
\end{proof}

\section{Proof of Theorem \ref{thm:third-linear}}

Let $p>3$ be a prime, and put
\[
a=\frac13,\quad b=\frac23,\qquad
A_j=\frac{(a)_j^3}{(j!)^3},\quad B_l=\frac{(b)_l^3}{(l!)^3}.
\]
The sum in Theorem \ref{thm:third-linear} equals
\[
S_p=\sum_{\substack{j,l\ge0\\j+l<p}}(2j+2l+1)A_jB_l=U_p+2V_p,
\]
where
\[
U_p=\sum_{\substack{j,l\ge0\\j+l<p}}(2j+a)A_jB_l,\qquad
V_p=\sum_{\substack{j,l\ge0\\j+l<p}}(l+a)A_jB_l.
\]
Here the alternating signs have cancelled since
$(a)_j/j!=(-1)^j\binom{-a}{j}$ and similarly for $b$.

Write $p=6q+1$ or $p=6q+5$ with $q\ge0$, and define $m,n,t$ by
\[
(m,n,t)=
\begin{cases}
(2q,4q,1/3)&\t{if}\ p=6q+1,\\
(4q+3,2q+1,2/3)&\t{if}\ p=6q+5.
\end{cases}
\]
Thus $m+n=p-1$, $a=-m+tp$, $b=-n+(1-t)p$, and
$t^3+(1-t)^3=1/3$.

\subsection*{The boundary contribution}

\begin{lemma}\label{lem:V}
With the notation above, we have $V_p\equiv p^2/3\pmod{p^4}$.
\end{lemma}

\begin{proof}
Put $Q(j,l)=j^2-jl+l^2$.
For $k\ge1$, the recurrences
$(j+1)^3 A_{j+1}=(j+a)^3 A_j$ and
$(l+1)^3 B_{l+1}=(l+b)^3 B_l$ give
\[
\begin{aligned}
\sum_{j+l=k}Q(j,l)A_jB_l
 &=\frac1k\sum_{j+l=k-1}\bigl((j+a)^3+(l+b)^3\bigr)A_jB_l=\sum_{j+l=k-1}Q(j+a,l+b)A_jB_l.
\end{aligned}
\]
Indeed, $u^3+v^3=(u+v)Q(u,v)$ and $a+b=1$.
As $Q(j+a,l+b)-Q(j,l)=l+a$, summing the shell differences yields the
exact boundary identity
\[
V_p=\sum_{j=0}^p Q(j,p-j)A_jB_{p-j}.
\]
For $1\le j<p$, either $j>m$ or $p-j>n$, so $A_jB_{p-j}\in p^3\Zp$. Thus, using $Q(j,p-j)=3j^2-3pj+p^2$, we get
\begin{equation}\label{eq:Vfirst}
V_p\equiv p^2(A_p+B_p)+3\sum_{j=1}^{p-1}j^2A_jB_{p-j}\pmod{p^4}.
\end{equation}

For the endpoint, cancellation of the factor $p$ gives
\[
\frac{(a)_p}{p!}
 =\frac{t(-1)^m}{\binom{p-1}{m}}
 \prod_{u=1}^m\l(1-\f{tp}u\r)\prod_{v=1}^n\l(1+\f{tp}v\r).
\]
By \eqref{p-1-u}, $H_n\equiv H_m\pmod p$, so the two products
together are $1\pmod{p^2}$. Also,
$\binom{p-1}{m}\equiv(-1)^m(1-pH_m)\pmod{p^2}$.
Interchanging $a,b$ (and $m,n$) gives the analogous formula for
$(b)_p/p!$. Cubing and adding, we obtain
\begin{equation}\label{eq:ApBp}
 A_p+B_p\equiv\bigl(t^3+(1-t)^3\bigr)(1+3pH_m)
 =\frac13+pH_m\pmod{p^2}.
\end{equation}

For $1\le j<p$, the exact identity
\[
A_jB_{p-j}=(-1)^j B_p\binom pj^3
                  \left(\frac{(a)_j}{(a-p)_j}\right)^3
\]
follows by reversing the last $j$ factors of $(b)_p$.
Modulo $p$, the quotient of rising factorials is $1$ for $j\le m$;
for $j>m$, cancel the factor $p$ to see that it is $t/(t-1)$.
With $B_p\equiv(1-t)^3\pmod p$ and
$\binom pj\equiv(-1)^{j-1}p/j\pmod{p^2}$, this gives
\[
A_jB_{p-j}\equiv
\begin{cases}
-p^3(1-t)^3/j^3\pmod{p^4}&\t{if}\ j\le m,\\
p^3t^3/j^3\pmod{p^4}&\t{if}\ j>m.
\end{cases}
\]
Substitution in \eqref{eq:Vfirst}, using $H_{p-1}\equiv0\pmod p$,
now yields
\[
V_p\equiv p^2\left(\frac13+pH_m\right)
 -3p^3\bigl((1-t)^3+t^3\bigr)H_m
 =\frac{p^2}{3}\pmod{p^4}.
\]
\end{proof}

\subsection*{The finite triangular sum}

For an integer $d$ with $0\le d<p$, define
\[
C_d(j)=(-1)^j\binom dj^3\quad(0\le j\le d)\ \ \t{and}\ \ 
R_d(z)=\frac{(-1)^d(d!)^3}{\prod_{i=0}^d(z-i)^3}.
\]
Set
\[
F_d(X)=\sum_{j=0}^d\frac{(-d+X)_j^3}{(j!)^3}\ \ \t{and}\ \ 
W_d(X)=\sum_{j=0}^d(2j-d+X)\frac{(-d+X)_j^3}{(j!)^3}.
\]
Write $\lambda=p/3$, $\alpha=3t$, $\beta=3(1-t)$, and
$r=\lfloor p/3\rfloor$. Define the polynomial
\[
P(X)=W_m(\alpha X)F_n(\beta X).
\]
If $p=6q+1$, then $r=m=2q$, $\alpha=1$ and $\beta=2$;
if $p=6q+5$, then $r=n=2q+1$, $\alpha=2$ and $\beta=1$.
Accordingly, put
\begin{equation}\label{eq:singular-tail}
 (T(z),G)=
 \begin{cases}
 ((2z-r)R_r(z),F_n(0))&\t{if}\ p\equiv1\pmod6,\\
 (R_r(z),W_m(0))&\t{if}\ p\equiv5\pmod6.
 \end{cases}
\end{equation}

\begin{lemma}[Reflection of the two tails]\label{lem:tails}
We have
\begin{equation}\label{eq:triangle-tail}
U_p\equiv P(\lambda)+\frac{G\lambda^3}{2}
              \sum_{j=r+1}^{p-1}T(j)\pmod{p^4}.
\end{equation}
\end{lemma}
\begin{proof}
For $z\in p\Zp$ and $j<p$, direct expansion gives
\begin{equation}\label{eq:tail-expansion}
\begin{aligned}
\frac{(-d+z)_j^3}{(j!)^3}&\equiv C_d(j)\pmod p &&(0\le j\le d),\\
\frac{(-d+z)_j^3}{(j!)^3}&\equiv z^3R_d(j)\pmod{p^4} &&(d<j<p).
\end{aligned}
\end{equation}
In the second case the three copies of the factor $z$ have been
extracted, and all remaining denominators are units.
The rectangle $0\le j\le m$, $0\le l\le n$ lies in $j+l<p$
and contributes exactly $P(\lambda)$.

In the first tail, $m<j<p$, $0\le l\le n$, the summand of $U_p$
is congruent modulo $p^4$ to
\[
(\alpha\lambda)^3(2j-m)R_m(j)C_n(l).
\]
The involution $(j,l)\mapsto(m+p-j,n-l)$ preserves the full tail
rectangle and exchanges $j+l<p$ with $j+l\ge p$, because the sum
of the old and new indices is $2p-1$. Moreover,
\[
R_d(d-z)=(-1)^{d+1}R_d(z)\  \ \t{and}\ \ 
C_d(d-j)=(-1)^d C_d(j).
\]
As $m+n=p-1$ is even, the coefficient of $(\alpha\lambda)^3$ in the
tail summand is invariant modulo $p$ under this involution.
Consequently, the part of the first tail in the triangle is congruent to
\[
\frac{(\alpha\lambda)^3}{2}F_n(0)
  \sum_{j=m+1}^{p-1}(2j-m)R_m(j)\pmod{p^4}.
\]

For the other tail, $0\le j\le m$, $n<l<p$, the same argument uses
$(j,l)\mapsto(m-j,n+p-l)$. The coefficient of $(\beta\lambda)^3$
is now $(2j-m)C_m(j)R_n(l)$; its sign under reflection is again
$(-1)^{m+n}=1$. The corresponding part of the triangle is therefore
\[
\frac{(\beta\lambda)^3}{2}W_m(0)
  \sum_{l=n+1}^{p-1}R_n(l)\pmod{p^4}.
\]
These two tails are disjoint. For even $m,n$, $W_m(0)=0$; for odd
$m,n$, $F_n(0)=0$, by binomial reflection.
The surviving contribution is exactly the term in
\eqref{eq:triangle-tail}, by \eqref{eq:singular-tail}.
\end{proof}

\subsection*{A finite identity for the surviving tail}

Write $\Z_{(p)}=\Q\cap\Zp$. Let $c_{i,s}$ be the partial-fraction
coefficients of the function $T$ in \eqref{eq:singular-tail}, and put
\begin{equation}\label{eq:tail-L}
 T(z)=\sum_{i=0}^r\sum_{s=1}^3\frac{c_{i,s}}{(z-i)^s}\ \ \t{and}\ \ 
 L=\sum_{i=0}^r\sum_{s=1}^3 c_{i,s}H_{r-i}^{(s)}.
\end{equation}
Here and below $H_0^{(s)}=0$. The coefficients $c_{i,s}$ lie in
$\Z_{(p)}$, since the nonzero differences of the integers
$0,\ldots,r$ are $p$-adic units. Also $T(r-z)=T(z)$ in both
parity cases, so $c_{r-i,s}=(-1)^s c_{i,s}$.
Summing the partial fractions over $r<j<p$ gives
\[
\sum_{j=r+1}^{p-1}T(j)
=\sum_{i=0}^r\sum_{s=1}^3 c_{i,s}H_{p-1-i}^{(s)}-L.
\]
For $1\le s\le 3$, we have $H_{p-1}^{(s)}\equiv0\pmod p$ and
$H_{p-1-i}^{(s)}\equiv(-1)^{s+1}H_i^{(s)}\pmod p$. Consequently,
by reflection of the coefficients,
\begin{equation}\label{eq:tail-comparison}
 \frac12\sum_{j=r+1}^{p-1}T(j)\equiv-L\pmod p.
\end{equation}

\subsection*{Two terminating summations and a coefficient comparison}

We now work entirely in formal power series over $\Q$.
The following lemma evaluates the polynomials $F_d$ and $W_d$
to the required orders, with a finite correction in the parity
in which the constant term vanishes.

\begin{lemma}\label{lem:finite-dixon-dougall}
For an integer $d\ge1$, let $J_d$ be either $F_d$ or $W_d$, and define $T_d(z)$ to be
$R_d(z)$ or $(2z-d)R_d(z)$, respectively. Write
\[
 T_d(z)=\sum_{i=0}^d\sum_{s=1}^3\frac{c_{i,s}^{(d)}}{(z-i)^s}\ \ \t{and}\ \ 
 L_d=\sum_{i=0}^d\sum_{s=1}^3 c_{i,s}^{(d)}H_{d-i}^{(s)}.
\]
Then the following formal congruence holds:
\begin{equation}\label{eq:finite-general}
 J_d(X)-\sigma L_dX^3\equiv
 X^\sigma \eta\frac{(c-3X/2)_{d+e}}{(c-X/2)_e^3}
 \pmod{X^{3+\sigma}},
\end{equation}
where $\sigma,c,e,\eta$ are given by
\[
\begin{array}{c|c|c|c|c|c}
 J_d & d & \sigma & c & e & \eta\\ \hline
 F_d & 2k   &0&1&k&(-1)^k\\
 F_d & 2k+1 &1&1/2&k+1&(-1)^k/2\\
 W_d & 2k   &1&1/2&k&(-1)^k\\
 W_d & 2k+1 &0&1&k&2(-1)^{k+1}
\end{array}
\]
\end{lemma}

\begin{proof}
Let $\epsilon=0$ for $F_d$ and $\epsilon=1$ for $W_d$.
For independent indeterminates $x,y$, define the terminating sum
\[
 A(x,y)=\sum_{j=0}^d (2j-d+x)^\epsilon
 \frac{(-d+x)_j(-d+y)_j(-d)_j}
 {j!(1+x-y)_j(1+x)_j}.
\]
Put $\kappa=1-\epsilon/2$, $\rho=\kappa-d/2$.
The terminating Dixon and Rogers--Dougall summations give
\begin{equation}\label{eq:finite-poised}
 A(x,y)=(-d+x)^\epsilon
 \frac{(1-d+x)_d(\kappa+d/2+x/2-y)_d}
 {(1+x-y)_d(\rho+x/2)_d}.
\end{equation}
Indeed, the finite Dixon identity, and the terminating very
well-poised identity in which one parameter cancels, respectively read
\[
\begin{aligned}
 \sum_{j=0}^d \frac{(a)_j(b)_j(-d)_j}
 {j!(1+a-b)_j(1+a+d)_j}
 &=\frac{(1+a)_d(1+a/2-b)_d}
 {(1+a-b)_d(1+a/2)_d},\\
 \sum_{j=0}^d (2j+a)\frac{(a)_j(b)_j(-d)_j}
 {j!(1+a-b)_j(1+a+d)_j}
 &=a\frac{(1+a/2-b-1/2)_d(1+a)_d}
 {(1+a-b)_d((1+a)/2)_d}.
\end{aligned}
\]
See \cite{Bailey,Slater} or \cite[formulas
16.4.4 and 16.4.9]{DLMF} for these terminating specializations; for the second, the additional upper
parameter is $(1+a)/2$, which cancels its corresponding lower
parameter, and the factor $(1+a/2)_j/(a/2)_j$ produces the weight.
Take $a=-d+x$, $b=-d+y$ to obtain \eqref{eq:finite-poised}.
We use these identities only as identities of rational functions.

The numerator of \eqref{eq:finite-poised} has one factor $x$,
and the denominator has one factor $x$ if $\sigma=0$, none
if $\sigma=1$. Hence $B(x,y)=x^{-\sigma}A(x,y)$ is regular at
$(0,0)$ and $B(0,0)\ne0$. Denote its coefficients by
$b_{ij}=[x^iy^j]B(x,y)$. Let $H=H_d$ and define
\begin{equation}\label{eq:coefficient-polynomial}
 \begin{aligned}
 Z(X)={}&b_{00}+(b_{10}+2b_{01})X+\bigl(-3b_{20}+3b_{11}+6b_{02}
                  +3H(b_{01}-b_{10})\bigr)X^2.
 \end{aligned}
\end{equation}
We first prove the algebraic comparison
\begin{equation}\label{eq:finite-coefficients}
 J_d(X)-\sigma L_dX^3\equiv X^\sigma Z(X)
 \pmod{X^{3+\sigma}}.
\end{equation}

For $0\le j\le d$, set
\[
 w=2j-d,\quad u_s=H_j^{(s)},\quad v_s=H_{d-j}^{(s)},\quad
 h_s=H_d^{(s)},\qquad u=u_1,\quad v=v_1.
\]
In particular $H=h_1$. Define the normalized summand factors
\[
 D(X)=\frac{(-d+X)_j^3}{(j!)^3 C_d(j)}\ \ \t{and}\ \ 
 E(x,y)=\frac{(-d+x)_j(-d+y)_j(-d)_j}
 {j!(1+x-y)_j(1+x)_j C_d(j)}.
\]
In the next coefficient calculations the index $j$ is suppressed.
Put $D_i=[X^i]D(X)$ and $E_{ab}=[x^ay^b]E(x,y)$.
Both normalized factors have constant term $1$.
Expanding the finite products gives, through total degree three,
\begin{equation}\label{eq:formal-logs}
\begin{gathered}
 \log D(X)=-3\sum_{s=1}^3\frac{h_s-v_s}{s}X^s,\\
 \log E(x,y)=-\sum_{s=1}^3\frac{h_s-v_s}{s}(x^s+y^s)+\sum_{s=1}^3\frac{(-1)^su_s}{s}\bigl((x-y)^s+x^s\bigr).
\end{gathered}
\end{equation}
Both equalities are understood modulo terms of total degree at
least four. The logarithm here is purely formal: for a series
$1+f$ with zero constant term in $f$, we use $f-f^2/2+f^3/3$ modulo terms
of degree at least four. The inverse operation for a series $g$
of zero constant term is $1+g+g^2/2+g^3/6$ to this order.

We record the needed coefficient identities explicitly. For an
expression $f$ in the harmonic numbers at $j$ and $d-j$, let
$f^\pm=(f\pm f^*)/2$, where $f^*$ interchanges $u_s$ and $v_s$
for every $s$ and fixes the $h_s$. Set
\[
 \begin{aligned}
 K_j&=\frac92(u-v)^2+\frac32(u_2+v_2),\\
 \ell_j&=v_3-3(u-v)v_2+K_j v,\\
 \ell'_j&=2v_2-6(u-v)v,\\
 \mathcal B_j&=D_2+3E_{20}-3E_{11}-6E_{02}
                        +3H(E_{10}-E_{01}),\\
 \mathcal C_j&=D_3+3E_{30}-3E_{21}-6E_{12}
                        +3H(E_{20}-E_{11}).
 \end{aligned}
\]
Here $\ell'_j$ is just a second expression, not a derivative.
By substituting \eqref{eq:formal-logs} into the formal exponential
and collecting coefficients,
\begin{equation}\label{eq:coefficient-reflections}
\begin{aligned}
 (D_1-E_{10}-2E_{01})^+&=0,&
 (D_1-E_{10})^-&=0,\\
 (D_2-E_{20}-2E_{11})^-&=0,&
 \mathcal B_j^+&=K_j,\\
 (D_1+3E_{10}-3E_{01}+3H)^-&=-6(u-v),&
 \mathcal C_j^-&=\ell_j^-.
\end{aligned}
\end{equation}
For clarity, if $g_s$ is the homogeneous part of degree $s$ of a
logarithm in \eqref{eq:formal-logs}, its exponential has successive
homogeneous parts $g_1$, $g_2+g_1^2/2$, and
$g_3+g_1g_2+g_1^3/6$. These expressions give all six equalities in
\eqref{eq:coefficient-reflections} by the indicated interchange.
For example, the cubic antisymmetric part on the right of the
last equality is
\[
 \ell_j^-=\frac{v_3-u_3}{2}
 -\frac32(u-v)(u_2+v_2)-\frac12(u-v)K_j.
\]
We also have $(\ell'_j)^+=u_2+v_2+3(u-v)^2=2K_j/3$.

The partial-fraction coefficients of $R_d$ at $z=j$, in order
of $(z-j)^{-3},(z-j)^{-2},(z-j)^{-1}$, are
\begin{equation}\label{eq:finite-residues}
 C_d(j),\quad -3C_d(j)(u-v),\quad C_d(j)K_j.
\end{equation}
Indeed, expand the factors $(z-i)^{-3}$, $i\ne j$, about $z=j$
to degree two. Multiplication by $2z-d=w+2(z-j)$ gives the
coefficients for $(2z-d)R_d(z)$. In particular
\begin{equation}\label{eq:finite-residue-sum}
 \sum_{j=0}^d C_d(j)K_j=0\ \ \t{and}\ \ 
 \sum_{j=0}^d C_d(j)\bigl(w K_j-6(u-v)\bigr)=0,
\end{equation}
because both rational functions decay faster than $1/z$ and the
sum of their coefficients of $(z-j)^{-1}$ is their coefficient
of $1/z$ at infinity. Also the definition of $L_d$ gives
\begin{equation}\label{eq:finite-local-L}
 L_d=\begin{cases}
     \sum_{j=0}^d C_d(j)\ell_j&\t{if}\ \epsilon=0,\\
     \sum_{j=0}^d C_d(j)(w\ell_j+\ell'_j)&\t{if}\ \varepsilon=1.
     \end{cases}
\end{equation}

We now sum the coefficient identities. Reflection $j\mapsto d-j$
takes $C_d(j)$ to $(-1)^d C_d(j)$ and $w$ to $-w$. Thus the
factor $w^\varepsilon C_d(j)$ selects the symmetric part when
$\sigma=0$, the antisymmetric part when $\sigma=1$.
When $\varepsilon=1$, the extra factor $X$ in $w+X$ (or $x$ in
$w+x$) selects the opposite parity.

If $\sigma=0$, then $B=A$ and the constant and linear coefficients
in \eqref{eq:finite-coefficients} agree by $D_0=E_{00}=1$
and the first identity in \eqref{eq:coefficient-reflections}.
For the quadratic coefficient, the difference (left minus right)
is the sum of $C_d(j)K_j$ if $\varepsilon=0$, and the sum of
$C_d(j)(wK_j-6(u-v))$ if $\varepsilon=1$, by
\eqref{eq:coefficient-reflections}. Both are zero by
\eqref{eq:finite-residue-sum}.

If $\sigma=1$, then $J_d(0)=0$ by reflection, and
$b_{ab}=[x^{a+1}y^b]A$. The coefficients of $X$ and $X^2$
agree by the first three identities of
\eqref{eq:coefficient-reflections} (the first also accounts for
the extra weight when $\varepsilon=1$).
For $X^3$, the difference before subtracting $L_d$ is
$\sum_j C_d(j)\mathcal C_j$ if $\varepsilon=0$ and
$\sum_j C_d(j)(w\mathcal C_j+\mathcal B_j)$ if $\varepsilon=1$.
In the first case this equals $L_d$ by the last identity of
\eqref{eq:coefficient-reflections} and \eqref{eq:finite-local-L}.
In the second case it differs from $L_d$ by
$\sum_j C_d(j)K_j/3$, since
$(\mathcal B_j-\ell'_j)^+=K_j/3$. This sum is zero by
\eqref{eq:finite-residue-sum}. This proves
\eqref{eq:finite-coefficients} in all four cases.

It remains to evaluate \eqref{eq:coefficient-polynomial}.
With $c,e$ as in the lemma, we have $c+e=\kappa+d/2$.
Write
\[
 H=H_d,\quad h=H_d^{(2)},\qquad
 g_s=\sum_{i=0}^{d-1}\frac{1}{(c+e+i)^s},\quad
 t_2=\sum_{i=0}^{e-1}\frac{1}{(c+i)^2}.
\]
Empty sums are zero. The finite product \eqref{eq:finite-poised}
gives
\[
 b_{00}=\eta\frac{(c)_{d+e}}{(c)_e^3}.
\]
To see the other coefficients, factor the normalized product as
\[
 \frac{B(x,y)}{b_{00}}=
 f(x)\prod_{i=0}^{d-1}
 \frac{1+(x/2-y)/(c+e+i)}{1+(x-y)/(1+i)},
\]
where $f(x)$ is the factor
$(-d+x)^\varepsilon(1-d+x)_d/(x^\sigma(\rho+x/2)_d)$
normalized to have constant term $1$. Define
\[
 I_s=\sum_{\substack{0\le i<d\\\rho+i\ne0}}
                 \frac{1}{(\rho+i)^s}.
\]
After canceling factors of $x$, the numerator of $f(x)$ is
proportional to $\prod_{i=1}^{d-1+\varepsilon}(1-x/i)$ and
the denominator to $\prod_{\rho+i\ne0}(1+x/(2(\rho+i)))$.
If $\varepsilon=0$, the nonzero entries in the latter product's
index interval pair with their negatives except for $d/2$,
so $I_1=2/d$ and $I_2=2t_2-4/d^2$. If $\varepsilon=1$,
they pair completely, giving $I_1=0$ and $I_2=2t_2$.
It follows in both cases that
\[
 \log f(x)\equiv -Hx+
 \left(-\frac{h}{2}+\frac{t_2}{4}\right)x^2\pmod{x^3}.
\]
The constant $b_{00}$ above also follows directly by pairing
these entries in the denominator at $x=0$ after any zero has
been canceled; a zero entry contributes a factor $1/2$ from
$x/2$. This gives the four constants $\eta$ in the table.

The degree-one and degree-two parts of the formal logarithm of
$B(x,y)/b_{00}$ are therefore
\[
 \begin{aligned}
 L_1&=\left(\frac{g_1}{2}-2H\right)x+(H-g_1)y,\\
 L_2&=\left(-\frac{h}{2}+\frac{t_2}{4}\right)x^2
      -\frac{g_2}{2}(x/2-y)^2+\frac h2(x-y)^2.
 \end{aligned}
\]
Using $1+L_1+L_2+L_1^2/2$ in
\eqref{eq:coefficient-polynomial} yields
\[
 \frac{Z(X)}{b_{00}}=1-\frac32g_1X+
     \left(\frac98 g_1^2-\frac98 g_2-\frac34t_2\right)X^2.
\]
On the other hand, the normalized finite product
$\eta(c-3X/2)_{d+e}/(b_{00}(c-X/2)_e^3)$ has formal
logarithm $-3g_1X/2-(9g_2/8+3t_2/4)X^2$ through degree two,
as follows by expanding its linear factors. Its coefficients thus
coincide with those of $Z(X)/b_{00}$ through degree two.
Together with \eqref{eq:finite-coefficients}, this proves
\eqref{eq:finite-general}.
\end{proof}

\subsection*{Application to the two residue classes}

Let $M=(p-1)/2$, $h=M-r$, and define
\begin{equation}\label{eq:finite-product}
 Q_p(X)=(-1)^M\,
 \frac{(1/2-3X/2)_M(1-3X)_{p-1}}
      {\bigl((1/2-X/2)_h(1-X)_r\bigr)^3}.
\end{equation}
We claim that
\begin{equation}\label{eq:formal-congruence}
 P(X)-GLX^3\equiv XQ_p(X)\pmod{X^4}
\end{equation}
as an identity of truncated formal series over $\Z_{(p)}$.
In fact, when $p=6q+1$, Lemma \ref{lem:finite-dixon-dougall} gives
\[
\begin{aligned}
 W_{2q}(X)-LX^3&\equiv(-1)^q X
 \frac{(1/2-3X/2)_{3q}}{(1/2-X/2)_q^3}\pmod{X^4},\\
 F_{4q}(2X)&\equiv
 \frac{(1-3X)_{6q}}{(1-X)_{2q}^3}\pmod{X^3}.
\end{aligned}
\]
Here $r=2q$, $M=3q$, $h=q$, and $G=F_{4q}(0)$.
When $p=6q+5$ the same lemma gives
\[
\begin{aligned}
 W_{4q+3}(2X)&\equiv 2
 \frac{(1-3X)_{6q+4}}{(1-X)_{2q+1}^3}\pmod{X^3},\\
 F_{2q+1}(X)-LX^3&\equiv\frac{(-1)^q}{2}X
 \frac{(1/2-3X/2)_{3q+2}}{(1/2-X/2)_{q+1}^3}\pmod{X^4}.
\end{aligned}
\]
Here $r=2q+1$, $M=3q+2$, $h=q+1$, and $G=W_{4q+3}(0)$.
Since the singular factor has zero constant term in both cases,
multiplication gives \eqref{eq:formal-congruence} over $\Q$.
The polynomials $P(X)$ and $GLX^3$ have $p$-integral
coefficients, and the denominator of $Q_p(X)$ at zero is a
$p$-adic unit since $r,h\le M<p$. This proves the claimed
formal congruence over $\Z_{(p)}$.

\begin{proof}[Completion of the proof of Theorem \ref{thm:third-linear}]
By \eqref{eq:triangle-tail} and \eqref{eq:tail-comparison},
$U_p\equiv P(\lambda)-GL\lambda^3\pmod{p^4}$.
Equation \eqref{eq:formal-congruence} then gives
\[
U_p\equiv\lambda Q_p(\lambda)\pmod{p^4}.
\]
Indeed, after multiplication by the unit denominator of $Q_p$,
\eqref{eq:formal-congruence} is a polynomial divisibility by $X^4$
in $\Z_{(p)}[X]$; evaluation at $X=\lambda\in p\Zp$ is valid
and the denominator remains a unit.

At $\lambda=p/3$, we have
\[
(1/2-3\lambda/2)_M=(-1)^MM!,\quad
(1-3\lambda)_{p-1}=(p-1)!,
\]
and
\[
(1/2-\lambda/2)_h(1-\lambda)_r
=(-1)^h\prod_{i=1}^{M}(i-\lambda),
\]
because $(1-\lambda)/2=\lambda-M$ and $h+r=M$.
Using $(p-1)!=(-1)^M M!\prod_{i=1}^M(i-p)$, we find
\[
U_p\equiv(-1)^{M+h}\lambda\prod_{i=1}^M
             \frac{1-p/i}{(1-p/(3i))^3}\pmod{p^4}.
\]
For each $1\le i\le M$, the factor in the product is congruent to
$1-p^2/(3i^2)\pmod{p^3}$. Since
$2H_M^{(2)}\equiv H_{p-1}^{(2)}\equiv0\pmod p$, the product is
$1\pmod{p^3}$. Finally, $(-1)^{M+h}=(-1)^r=\jacob{p}{3}$.
Therefore
\[
U_p\equiv\frac p3\jacob{p}{3}\pmod{p^4}.
\]
Combining this with Lemma \ref{lem:V}, we conclude that
\[
S_p=U_p+2V_p\equiv\frac p3\left(\jacob{p}{3}+2p\right)\pmod{p^4},
\]
as desired.
\end{proof}

\section{Proof of Theorem \ref{thm:variable}}

\begin{proof}[Proof of Theorem \ref{thm:variable}]

Let $S=S_p(x)$ denote the sum in the theorem. First let $p=3$. The hypothesis in (i) is automatic. Modulo $9$, the $k=1$ term vanishes because $(2\cdot1+1)^3=27$. Hence
	\[
	S_3(x)\equiv1+5^3I(x)\pmod9,
	\]
	where
	\[
	I(x)=\binom{x-1}{2}^3+(-x)^3(x-1)^3+\binom{-x}{2}^3.
	\]
	A direct simplification gives
	\[
	I(x)-1=-\frac34x(x-1)(x-3)(x+2)(x^2-x+1).
	\]
	For every $x\in\mathbb Z_3$, either $x(x-1)\equiv0\pmod3$ or
$x\equiv2\pmod3$, in which case $x^2-x+1\equiv0\pmod3$; hence $I(x)\equiv1\pmod9$ and $S_3(x)\equiv1+8\equiv0\pmod9$.
	
	Assume now that $p>3$. Choose $n\in\{0,1,\ldots,p-1\}$ such that
	\[
	-x\equiv n\pmod p,
	\qquad N=p-1-n.
	\]
	Write
	\[
	-x=n+sp,
	\qquad x-1=N+tp.
	\]
	Since $(-x)+(x-1)=-1$ and $n+N=p-1$, we have
	\begin{equation}
		s+t=-1. \label{s+t,-1}
	\end{equation}
	
	By Lemma \ref{lem:binom-expansion}, the triangular sum is congruent modulo $p^2$ to the rectangle
	\[
	S\equiv\sum_{i=0}^n\sum_{\ell=0}^N
	(-1)^{i+\ell}X^3\binom{-x}{i}^3\binom{x-1}{\ell}^3\pmod {p^2},
	\qquad X=2i+2\ell+1.
	\]
	Using Lemma \ref{lem:binom-expansion},
	\begin{equation}
		S\equiv T_0+3p(sT_1+tT_2)\pmod {p^2}, \label{S,T0T1T2,p2}
	\end{equation}
	where
	\[
	T_0=\sum_{i=0}^n\sum_{\ell=0}^N(-1)^{i+\ell}X^3\binom ni^3\binom N\ell^3,
	\]
	\[
	T_1=\sum_{i=0}^n\sum_{\ell=0}^N(-1)^{i+\ell}X^3\binom ni^3\binom N\ell^3(H_n-H_{n-i}),
	\]
	\[
	T_2=\sum_{i=0}^n\sum_{\ell=0}^N(-1)^{i+\ell}X^3\binom ni^3\binom N\ell^3(H_N-H_{N-\ell}).
	\]
	Let
	\begin{equation}
		U=\sum_{i=0}^n\sum_{\ell=0}^N(-1)^{i+\ell}X^2\binom ni^3\binom N\ell^3.  \label{U,n,N}
	\end{equation}

	The involution $(i,\ell)\mapsto(n-i,N-\ell)$ preserves the sign and replaces $X$ by $2p-X$. Therefore
	\begin{equation}
		T_0\equiv3pU\pmod {p^2}.  \label{T0,3pU,p2}
	\end{equation}
	
	We next prove when $T_1\equiv U\pmod p$ and $T_2\equiv U\pmod p$. For $0\le m\le p-1$ define
	\[
	P_m(Z)=\frac1{(m!)^3}\prod_{r=1}^m(Z+r)^3\in\Fp[Z].
	\]
	Then
	\begin{equation}
		P_N(i)\equiv(-1)^i\binom ni^3\quad(0\le i\le n),
		\qquad P_N(i)=0\quad(n<i\le p-1), \label{PN}
	\end{equation}
	and similarly
	\begin{equation}
		P_n(\ell)\equiv(-1)^\ell\binom N\ell^3\quad(0\le\ell\le N),
		\qquad P_n(\ell)=0\quad(N<\ell\le p-1).                          \label{Pn}
	\end{equation}
	
	Let
	\[
	F(Y,Z)=(2Y+2Z+1)^3P_N(Y)P_n(Z).
	\]
	A complete sum of $\partial F/\partial Y$ over $\Fp^2$ vanishes
if either $\deg_Y F<2p-1$ or $\deg_Z F<p-1$.
Indeed, for a monomial $Y^aZ^b$ the derivative contributes
$aY^{a-1}Z^b$ if $a>0$. A nonzero complete sum over $Y$ requires
$a-1$ to be a positive multiple of $p-1$; the first such $a=p$
has coefficient zero in $\Fp$. This proves the first criterion;
the second follows directly by summing powers of $Z$. Since
	\[
	\deg_YF=3p-3n,
	\qquad
	\deg_ZF=3n+3,
	\]
	this holds if
	\begin{equation}
		3n\notin[p-4,p+1].                              \label{3n,p-4,p+1}
	\end{equation}
	
	Under \eqref{3n,p-4,p+1}, applying the involution to $T_1$ and using \eqref{p-1-u} gives
	\[
	2T_1\equiv\sum_{i,\ell}(-1)^{i+\ell}X^3\binom ni^3\binom N\ell^3(H_i-H_{n-i})\pmod p.
	\]
	For $0\le i\le n$,
	\[
	H_i-H_{n-i}\equiv H_i-H_{N+i}=-\sum_{r=1}^N\frac1{i+r}\pmod p.
	\]
	Because $P_N'(Y)=3P_N(Y)\sum_{r=1}^N(Y+r)^{-1}$ at every point where $P_N(Y)
e0$, and $P_N'$ also vanishes at the extra roots $n+1,\ldots,p-1$, the last congruence becomes
	\[
	2T_1\equiv-\frac13\sum_{Y,Z\in\Fp}(2Y+2Z+1)^3P_N'(Y)P_n(Z)\pmod p.
	\]
	Since $\sum_{Y,Z\in\Fp}\partial F/\partial Y=0$ and
	\[
	\frac{\partial F}{\partial Y}=6(2Y+2Z+1)^2P_N(Y)P_n(Z)
	+(2Y+2Z+1)^3P_N'(Y)P_n(Z),
	\]
	we obtain
	\begin{equation}
		T_1\equiv U\pmod p  \label{T1,U,p}
	\end{equation}
	
	whenever \eqref{3n,p-4,p+1} holds.
	
	The same argument with $Z$ in place of $Y$ gives
	\begin{equation}
		T_2\equiv U\pmod p  \label{T2,U,p}
	\end{equation}
	whenever
	\begin{equation}
		3n\notin[2p-4,2p+1]. \label{3n,2p-4,2p+1}
	\end{equation}
	
	Now assume the hypothesis in (i). Since $n\equiv-x\pmod p$,
	\begin{equation}
		3n\not\equiv 1,-1,-2,-4\pmod p. \label{3n,p}
	\end{equation}
	
	If $3n$ lay in $[p-4,p+1]$, its residue modulo $p$ would be one of $-4,-3,-2,-1,0,1$; since $3n$ is divisible by $3$ and $p>3$, the only possible residues among these are $-4,-2,-1,1$, contradicting \eqref{3n,p}. Hence \eqref{3n,p-4,p+1} holds. The same argument applied to $[2p-4,2p+1]$ gives \eqref{3n,2p-4,2p+1}. Therefore $T_1\equiv T_2\equiv U\pmod p$. From \eqref{s+t,-1}, \eqref{S,T0T1T2,p2}, and \eqref{T0,3pU,p2},
	\[
	S\equiv3pU+3p(s+t)U=0\pmod {p^2}.
	\]
	This proves (i) for $p>3$.
	
	For (ii), put $\chi=\jacob{p}{3}$ and $m=(p-\chi)/3$. If $x=m$, then $n=p-m$, $s=-1$, $t=0$, and $3n=2p+\chi$. Since $p>5$, this integer is not in $[p-4,p+1]$, so $T_1\equiv U\pmod p$; then \eqref{S,T0T1T2,p2} and \eqref{T0,3pU,p2} give $S\equiv0\pmod {p^2}$. If $x=-m$, then $n=m$, $s=0$, $t=-1$, and $3n=p-\chi$. Since $p>5$, this is not in $[2p-4,2p+1]$, so $T_2\equiv U\pmod p$, and again $S\equiv0\pmod {p^2}$. This finishes the proof.
\end{proof}

\end{document}